\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.04in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,xcolor,booktabs,array,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{153F52}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Cut spaces, bounded orientations, and six-divisible subgraphs},pdfauthor={Nick Etz}}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}\newcommand{\F}{\mathbb F}
\title{\textbf{Cut spaces, bounded orientations, and six-divisible subgraphs}}
\author{Nick Etz}
\date{December 27, 2026}
\begin{document}\maketitle
\begin{abstract}
Let $f(n,k)$ be the maximum number of edges of a loopless multigraph on $n$ vertices with no nonempty subgraph whose degrees are all divisible by $k$. We prove that $5+\frac1{38}\le\lim_n f(n,6)/n\le6.997$, improving the previous bounds $5+\frac1{44}$ and $7$. More precisely, $5n-3+\lfloor(n-4)/38\rfloor\le f(n,6)\le6.997\,n-1.938$ for every $n\ge4$. In particular, the Alon--Friedland--Kalai conjecture fails for every $n\ge156$. Both bounds are verified in Lean~4.
\end{abstract}

\section{Introduction}
Alon, Friedland and Kalai determined $f(n,k)$ for prime powers $k$~\cite[Thm.~3.1, Prop.~3.2(ii), Remark~3.6]{AFK} and conjectured $f(n,k)\le(k-1)n$ for every $k$ and $n\ge3$~\cite[Conj.~3.7]{AFK}. They also stated the corresponding bound for integer vectors, which is the van Emde Boas--Kruyswijk conjecture on the Davenport constant~\cite[\S12]{vEBK}, and noted that it implies their conjecture~\cite[Conj.~A.5]{AFK}. Ning~\cite{Ning} disproved the graph conjecture for $k=6$, building on the counterexamples of Gao, Geroldinger, Wang and Zeng~\cite{GGWZ} to the van Emde Boas--Kruyswijk conjecture. Ning's counterexample on $265$ vertices has been checked independently in Lean~4 by Iftode~\cite{Iftode}.

Disjoint union makes $f(n,k)$ superadditive in $n$, and $f(n,k)=O(n)$ for every $k$. Hasanvand~\cite[Thm.~6.8]{Hasanvand} shows that a loopless multigraph with more than $(2r_k-\frac52)(n-1)$ edges has a nonempty bipartite $k$-divisible subgraph, where $r_k$ is the least prime power at least $k$, and Berthe et al.~\cite[Lemma~5]{Berthe} prove a bound of the same kind for simple graphs. Both arguments split vertices to reduce to the prime-power case. So $f_k=\lim_n f(n,k)/n$ exists for every $k$ by Fekete's lemma. For $k=6$, Ning's results give
\[5+\tfrac1{44}\le f_6\le 7,\]
the upper bound following from $f(n,8)=7n-4$ by vertex splitting as in~\cite{Hasanvand,Berthe} and Petersen's $2$-factor theorem~\cite{Petersen}.

\begin{theorem}\label{main}
A loopless multigraph with $n\ge1$ vertices and $m$ edges and no nonempty $6$-divisible subgraph satisfies $m\le 6.997\,n-1.938$. In particular $f_6<7$, and $f(n,6)<7n-4$ for $n\ge688$.
\end{theorem}

\begin{theorem}\label{lower}
For every $t\ge0$ there is a loopless multigraph with $38t+4$ vertices, $191t+17$ edges and no nonempty $6$-divisible subgraph. Hence $f_6\ge\frac{191}{38}=5+\frac1{38}$. Moreover $f(n,6)\ge5n-3+\lfloor(n-4)/38\rfloor$ for every $n\ge4$.
\end{theorem}

The last bound exceeds $5n$ for every $n\ge156$, so the conjecture of~\cite{AFK} fails for all such $n$, and the case $t=4$ gives $f(156,6)\ge781$.
\begin{center}\begin{tabular}{lll}\toprule
Source & Lower bound on $f(n,6)$ & Exceeds $5n$ for\\\midrule
Alon, Friedland and Kalai~\cite{AFK} & $5n-3$ & no $n$\\
Ning~\cite[\S4]{Ning} & $5n-5+\lfloor(n-1)/44\rfloor$ \ ($n\ge45$) & $n\ge265$\\
Theorem~\ref{lower} & $5n-3+\lfloor(n-4)/38\rfloor$ \ ($n\ge4$) & $n\ge156$\\\bottomrule
\end{tabular}\end{center}
The lower bound comes from repeatedly replacing an edge by a fixed multigraph with $38$ internal vertices and $192$ edges; each replacement increases $m-5n$ by one. Section~\ref{sec:lower} formulates this mechanism for every modulus (Proposition~\ref{blocks}).

The starting point for the upper bound is a sphere-covering count from the theory of Davenport constants. Let $\mathsf D(C_6^r)$ be the least length such that every sequence of that length in $C_6^r$ has a nonempty zero-sum subsequence, so that $f(n,6)\le\mathsf D(C_6^n)-1$. A criterion of Han and Zhang~\cite[Prop.~2.4]{HZ}, applied with $P=C_3^r$ and $H=C_2^r$, bounds $\mathsf D(C_6^r)$ by comparing $2^{N-r}$ with the volume of a Hamming ball of radius $2r$ in $\{0,1\}^N$. Liu~\cite[Thm.~3.1]{Liu} strengthens this to a bound on the covering radius of a binary code, and his Corollary~3.7 gives $\mathsf D(C_6^r)\le\lfloor\lambda r\rfloor+1$ with $\lambda=7.0807\ldots$. This narrowly misses $7$.

For graphs the binary code is the cut space, and Liu's argument gives a representative with at most $2n$ edges in each of its cosets. The same argument gives more: each coset contains a representative with an orientation of maximum indegree two (Lemma~\ref{cap}). The $2n$ units of capacity are then attached to vertices, two at each, and a representative that leaves capacity unused at a vertex can be charged for it. Since each edge meets only two vertices, Cauchy--Schwarz separates these charges (Lemma~\ref{cs}), and this brings the constant below $7$.

\subsection*{Provenance statement}
Nick Etz conceived and directed the research project and takes responsibility for the content of the paper. Astra 6.3 (OpenAI) and Claude Opus 5.6 (Anthropic) contributed substantially to the proof strategy, search programs and certificates, the Lean 4 formalization, and the drafting of the manuscript. Every numbered result is machine-checked in Lean; results quoted from other papers are not. All data, checkers and the Lean development are in the accompanying repository~\cite{repo}.

\section{The capacity lemma}
Let $G=(V,E)$ be as in Theorem~\ref{main}. For $W\subseteq V$ let $\delta(W)$ be the set of edges with exactly one end in $W$.

\begin{lemma}\label{cap}
For every $A\subseteq E$ there is $W\subseteq V$ such that $T=A\,\triangle\,\delta(W)$ has an orientation in which every vertex has indegree at most two.
\end{lemma}
\begin{proof}
For $X\subseteq E$ let $\chi_e(X)=-1$ if $e\in X$ and $1$ otherwise. Work in $\F_3$ and set
\[\Phi(X)=\prod_{v}\bigl(1+(-1)^{d_X(v)}\bigr)\bigl(1-d_X(v)^2\bigr).\]
If $X\ne\emptyset$, some $d_X(v)$ is not divisible by $6$. If it is odd the first factor at $v$ vanishes; if it is not divisible by $3$ the second does. So $\Phi(X)=0$, while $\Phi(\emptyset)=2^n\neq0$. Hence, writing $\chi^A=\prod_{e\in A}\chi_e$,
\begin{equation}\label{nz}\sum_{X\subseteq E}\chi^A(X)\,\Phi(X)=2^n\ne0 .\end{equation}

First, $(-1)^{d_X(v)}=\prod_{e\ni v}\chi_e(X)$, so $\prod_v(1+(-1)^{d_X(v)})=\sum_{W\subseteq V}\chi^{\delta(W)}$, since an edge with both ends in $W$ contributes $\chi_e^2=1$. Second, in $\F_3$ we have $d_X(v)=\sum_{e\ni v}(\chi_e(X)-1)$, so $1-d_X(v)^2$ is a linear combination of monomials $\mu_v$, each a product of at most two variables $\chi_e$ with $e\ni v$.

By \eqref{nz} there are $W$ and a choice of $\mu_v$ for each $v$ with $\sum_X \chi^A\chi^{\delta(W)}\prod_v\mu_v\neq0$. A monomial has nonzero sum over all $X$ only if every exponent is even. With $T=A\triangle\delta(W)$, each $e\in T$ therefore occurs in some $\mu_v$ with $e\ni v$. Orient each edge of $T$ towards one such endpoint $v$. Since $\mu_v$ involves at most two variables, $v$ receives at most two edges.
\end{proof}

By Hakimi's theorem~\cite{Hakimi}, the conclusion is equivalent to saying that every set $S$ of vertices spans at most $2|S|$ edges of $T$. Equivalently, $T$ is a union of two pseudoforests, an independent set in the union of two copies of the bicircular matroid of $G$~\cite{Matthews}. The rest of the proof uses only the following consequence. For $T\subseteq E$ let $d_T(v)$ be the degree of $v$ in $T$, and put
\[D(T)=\sum_{v\in V}\max(0,\,2-d_T(v)).\]

\begin{corollary}\label{capcount}
The set $T$ of Lemma~\ref{cap} satisfies $|T|+D(T)\le 2n$.
\end{corollary}
\begin{proof}
A vertex $v$ receives at most $\min(2,d_T(v))$ edges, so $|T|\le\sum_v\min(2,d_T(v))=2n-D(T)$.
\end{proof}

Call $T$ \emph{good} if $|T|+D(T)\le2n$. By Lemma~\ref{cap} and Corollary~\ref{capcount}, every coset of the cut space contains a good set, and for $n\ge1$ the cut space has dimension at most $n-1$. Hence
\begin{equation}\label{count}2^m\le2^{n-1}\cdot\#\{\text{good }T\}.\end{equation}

\section{Charging for unused capacity}
Fix $p\in(0,\frac12)$, and put $q=1-p$ and $z=p/q<1$. Let $X$ contain each edge independently with probability $p$. A good $T$ has
\[\Pr(X=T)\,z^{D(T)}=q^m z^{|T|+D(T)}\ge q^mz^{2n}.\]
Summing over good $T$ and using \eqref{count} with Corollary~\ref{capcount},
\begin{equation}\label{low}2^{m-n+1}q^mz^{2n}\le\E\bigl[z^{D(X)}\bigr].\end{equation}

\begin{lemma}\label{cs}
For each $v$ let $f_v\ge0$ be a function of the bits of the edges at $v$. Then $\bigl(\E\prod_vf_v\bigr)^2\le\prod_v\E f_v^2$.
\end{lemma}
\begin{proof}
This is the case of Finner's generalized H\"older inequality~\cite{Finner} in which every coordinate is shared by exactly two of the functions. For completeness, induct on the number of edges. Integrate the bit of an edge $e=ab$ with all others fixed. Only $f_a$ and $f_b$ depend on it, and $a\ne b$, so by Cauchy--Schwarz its average is at most the product obtained by replacing $f_a$ and $f_b$ with their root mean squares over that bit. The new functions satisfy the hypothesis on the remaining edges, and their second moments are unchanged.
\end{proof}

Apply this to $f_v=z^{\max(0,2-d_X(v))}$. If $v$ has degree $d$ in $G$, then
\[\E f_v^2=\Gamma(d):=1-q^d(1-z^4)-dpq^{d-1}(1-z^2).\]

For any $b\ge1$, set $a=\sup_{d\ge0}\Gamma(d)/b^d$, which is at most $1$. Squaring \eqref{low}, applying Lemma~\ref{cs} and using $\Gamma(d)\le ab^d$ with $\sum_vd(v)=2m$ gives
\[4^{m-n+1}q^{2m}z^{4n}\le\prod_v\Gamma(d(v))\le a^nb^{2m},\]
and hence, whenever $b<2q$,
\begin{equation}\label{opt}m\le\frac{\log(4a/z^4)}{\log(4q^2/b^2)}\,n-\frac{\log4}{\log(4q^2/b^2)}.\end{equation}
Minimizing the coefficient of $n$ in \eqref{opt} numerically gives about $6.99694$, near $p=0.269$ and $b=1.0213$. The supremum defining $a$ is then attained at $d=14$, and $d=13$ is within $10^{-6}$ of it. We use the convenient rational values $p=\frac{27}{100}$ and $b=\frac{255269}{250000}$, which give $6.99697$, and round $a$ up.

\begin{lemma}\label{one}
Let $p=\frac{27}{100}$, $a=\frac{69709}{100000}$ and $b=\frac{255269}{250000}$. Then $\Gamma(d)\le ab^d$ for every integer $d\ge0$.
\end{lemma}
\begin{proof}
For $d\ge18$, $ab^d\ge ab^{18}>1\ge\Gamma(d)$. The cases $0\le d\le17$ are checked in exact rational arithmetic.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Take $p=\frac{27}{100}$, so $q=\frac{73}{100}$ and $z=\frac{27}{73}$. As above, Lemmas~\ref{cs} and~\ref{one} give
\[4^{m-n+1}q^{2m}z^{4n}\le\prod_v\Gamma(d(v))\le a^nb^{2m}.\]
Hence $4\alpha^m\le\beta^n$, where
\[\alpha=\frac{4q^2}{b^2}=\frac{133225000000}{65162262361},\qquad\beta=\frac{4a}{z^4}=\frac{1979612981869}{13286025000}.\]
Exact integer computations give $\beta^{1000}\le\alpha^{6997}$ and $\alpha^{1938}\le4^{1000}$. So
\[\alpha^{1000m+1938}\le(4\alpha^m)^{1000}\le\beta^{1000n}\le\alpha^{6997n},\]
and since $\alpha>1$, it follows that $1000m+1938\le6997n$.
\end{proof}

Applying Theorem~\ref{main} to each connected component, an example with $n$ vertices and $c$ components, isolated vertices included, has $m\le6.997n-1.938c$.

\begin{remark}[The role of the deficiency]\label{rem:def}
Inequality~\eqref{low} holds for any function $D'$ with $|T|+D'(T)\le2n$ whenever $T$ has an orientation of maximum indegree two. Let $\Psi(T)$ be the number of slots left empty by a maximum assignment of the edges of $T$ to their endpoints, two slots per vertex. Then $D(T)\le\Psi(T)$, with $\Psi(T)=2n-|T|$ when such an orientation exists. The advantage of $D$ is that it is a sum of functions of single vertices, which is what makes Lemma~\ref{cs} applicable.
\end{remark}

\section{The lower bound}\label{sec:lower}
The construction combines the closing triangle and the padding by vertices of degree $k-1$ from the extremal construction of Alon, Friedland and Kalai~\cite[\S3]{AFK}, the zero-sum-free pattern and degree-six gadgets of Ning~\cite[\S4]{Ning}, and the substitution argument of Gao, Geroldinger, Wang and Zeng~\cite[\S3]{GGWZ}. The saving comes from a reusable signal block, in which one auxiliary vertex supplies a negative coefficient to several gadgets at once. A \emph{selection} is a set of edges. It is \emph{divisible} at $v$ if its degree there is divisible by $k$.

\subsection{Signal blocks}
\begin{definition}
Let $k\ge3$. A \emph{signal block} for $k$ is a loopless multigraph with two distinguished vertices $x$ and $w$, its \emph{ports}, and $h$ further \emph{private} vertices, with at least one edge at $w$, such that every nonempty selection that is divisible at all private vertices has degree $1$ modulo $k$ at $x$.
\end{definition}

Write $g(n,k)=(k-1)n$ for odd $k$ and $g(n,k)=(k-1)n-k/2$ for even $k$. This is the lower bound of Alon, Friedland and Kalai, which is attained when $k$ is a prime power~\cite[Thm.~3.1, Prop.~3.2(ii), Remark~3.6]{AFK}.

\begin{proposition}\label{blocks}
Let $k\ge3$. If there is a signal block for $k$ with $h\ge1$ private vertices and $e$ edges, then
\[f(n,k)\ge g(n,k)+\bigl(e-1-(k-1)h\bigr)\Bigl\lfloor\frac{n-4}h\Bigr\rfloor\qquad(n\ge4).\]
More precisely, for every $t\ge0$ there is a loopless multigraph with $ht+4$ vertices and $(e-1)t+3(k-1)+c_0$ edges and no nonempty $k$-divisible subgraph, where $c_0=k-1$ for odd $k$ and $c_0=k/2-1$ for even $k$. In particular $\liminf_{n\to\infty}f(n,k)/n\ge(e-1)/h$.
\end{proposition}
\begin{proof}
Call a multigraph with a vertex $w$ \emph{rooted} if it has an edge at $w$ and every selection divisible at all vertices other than $w$ is empty. Start with $k-1$ parallel edges $xw$, which is rooted.

Given a rooted graph, replace one edge $vw$ by a copy of the block, identifying its ports $x$ and $w$ with $v$ and $w$. Rootedness is preserved. Indeed, in a selection divisible away from $w$, the edges in the block are either absent or contribute $1$ modulo $k$ at $v$, and in the latter case they can be replaced by the edge $vw$; either way we obtain a selection of the previous graph, divisible away from $w$, which is nonempty if the original one was, so the original selection is empty. Each replacement adds $h$ vertices and $e-1$ edges, and it can be repeated because the new block has an edge at $w$.

After $t$ replacements, close with the triangle of~\cite{AFK}: add two vertices $o_1$ and $o_2$, with $k-1$ edges $wo_1$, $k-1$ edges $wo_2$ and $c_0$ edges $o_1o_2$. In a $k$-divisible selection, the part in the rooted graph is divisible away from $w$, so it is empty. If $a$, $b$ and $c$ edges are selected from the three bundles, then
\[a+b\equiv a+c\equiv b+c\equiv0\pmod k.\]
Thus $2c\equiv0\pmod k$, which forces $c=0$ since $c\le c_0$, and then $a=b=0$ since $a,b\le k-1$. The graph has $ht+4$ vertices and $(k-1)+(e-1)t+2(k-1)+c_0$ edges, as claimed.

Finally, for $n=ht+4+r$ with $0\le r<h$, add $r$ new vertices one at a time, each joined to an existing vertex by $k-1$ parallel edges, as in~\cite{AFK}. A new vertex forces its edges to be absent from any $k$-divisible selection. Since $(k-1)-c_0$ equals $k/2$ for even $k$ and $0$ for odd $k$, the result has $g(n,k)+(e-1-(k-1)h)t$ edges. Dividing by $n$ gives the bound on the $\liminf$.
\end{proof}

No two vertices of a signal block are joined by $k$ or more edges, since $k$ of them would form a selection with degree $0$ at $x$. For fixed $k$ and $h$ the search for a block with larger ratio $(e-1)/h$ is therefore finite.

\subsection{Paths and sign reversal}
From now on $k=6$, and degrees of selections are read modulo $6$.
Let $L$ be a list of $d$ terminals, with repetition. Take a path on $s$ new vertices, where $s\ge1$ is least with $4s+2\ge d$. Join path vertices to the entries of $L$, one edge per entry, and to a fixed vertex $w$, so that every path vertex has degree exactly $6$. Call the result $P(L)$. It has $5s+1$ edges. A selection divisible at the path vertices contains all of these edges or none, since a path vertex met by the selection has all six of its edges selected, and the path is connected. We say $P(L)$ is \emph{active} in the first case.

If $y$ is joined to $f$ by five parallel edges and the other selected edges contribute $r$ at $y$, then divisibility at $y$ forces the five edges to contribute exactly $-r$ at $f$. So any number of gadgets can use $y$ in place of $-f$.

\subsection{\texorpdfstring{A signal block for $k=6$}{A signal block for k=6}}
Take ports $x$ and $w$, write $F_1=x$, and take private vertices $F_2$, $u$ and, for $i=1,2,3$, $a_i,b_i,c_i,f_i,y_i$. For each $i$, omitting the index:
\begin{itemize}
\item join each of $a$, $b$, $c$ to $w$ by two edges and to $f$ by three edges;
\item add three edges $fw$ and five edges $fy$;
\item add $Z=P(a,b,c,y,y)$, which has one path vertex.
\end{itemize}
Then add four edges $F_2w$, two edges $uF_1$, two edges $uF_2$, and the paths
\[R=P(u,3F_1,3F_2,y_1,y_2,y_3),\ \ A_i=P(u,F_1,F_2,L_i,5a_i,b_i,y_i),\ \ B_i=P(u,F_1,F_2,L_i,5b_i,c_i,y_i),\]
where coefficients denote repetition, $L_1=3F_1$, $L_2=3F_2$ and $L_3$ is empty. The lists have length $10$ for $R,A_3,B_3$ and $13$ for the other four, so these seven paths have $3\cdot2+4\cdot3=18$ path vertices and $5\cdot18+7=97$ edges. The block therefore has $2+3\cdot6+18=38$ private vertices and $3\cdot29+8+97=192$ edges.

\begin{lemma}\label{group}
In a selection divisible at all private vertices, for each $i$ it is impossible that exactly two of $R,A_i,B_i$ are active. If none is active, the selection contains no edge of the $i$-th group.
\end{lemma}
\begin{proof}
Let $\zeta\in\{0,1\}$ indicate whether $Z$ is active. Suppose exactly two of the three paths are active. Their contributions at $a,b,c$ are $-1,1,0$ in some order, and they contribute $2$ at $y$, so the edges $fy$ contribute $-2-2\zeta$ at $f$.

If $\zeta=0$, the vertices among $a,b,c$ with inputs $1,-1,0$ need $5,1,0$ of their edges to $w$ and $f$. These send $3$ or $4$ edges to $f$, so the residue at $f$ is $1$ or $2$. If $\zeta=1$, the inputs become $2,0,1$, and the vertices need $4,0,5$ edges. These send $5$ or $6$ edges to $f$, so with $-4$ from $fy$ the residue is again $1$ or $2$. The three edges $fw$ cannot cancel either residue.

If none is active and $\zeta=1$, each of $a,b,c$ needs all five edges, and the residue at $f$ is $9-2\equiv1$, again impossible. If none is active and $\zeta=0$, then no edge at $a,b,c$ or $y$ is selected, and hence no edge $fw$.
\end{proof}

\begin{lemma}\label{signal}
The resulting multigraph is a signal block for $k=6$, with $38$ private vertices and $192$ edges.
\end{lemma}
\begin{proof}
Add four temporary edges $F_1w$. We show that a selection divisible at every vertex except possibly $w$ is then empty. This suffices, since a residue other than $1$ at $x$ could be cancelled by at most four temporary edges.

Let $\tau$ indicate whether $R$ is active, let $k_i$ be the number of active paths among $A_i,B_i$, and let $r_1$ and $r_2$ be the numbers of selected edges $uF_2$ and $uF_1$. Then $d(u)=\tau+k_1+k_2+k_3+r_1+r_2$. For $i=1,2$, the degree at $F_i$ without its edges to $w$ is $d(u)+2\tau+3k_i-r_i$. As $d(u)\equiv0$ and only four edges $F_iw$ are available,
\begin{equation}\label{res}2\tau+3k_i-r_i\not\equiv1\pmod6\qquad(i=1,2).\end{equation}

Suppose $\tau=0$. By Lemma~\ref{group}, $k_i\le1$ for each $i$, and \eqref{res} excludes $(k_i,r_i)=(1,2)$. Hence $k_i+r_i\le2$ for $i=1,2$ and $d(u)\le5$. Hence $d(u)=0$, and all the variables vanish. By Lemma~\ref{group} no edge of any group is selected, and then no edge $F_iw$ is.

Suppose $\tau=1$. By Lemma~\ref{group}, $k_i\in\{0,2\}$ for each $i$, and \eqref{res} gives $r_i\ne1$. Then $d(u)$ is odd, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{lower}]
Apply Proposition~\ref{blocks} to the block of Lemma~\ref{signal}, with $k=6$, $h=38$ and $e=192$. Then $e-1-(k-1)h=1$ and $g(n,6)=5n-3$, which gives the bound for $n\ge4$. At $n=38t+4$ the graphs have $191t+17$ edges.
\end{proof}

For $t=4$, replacing four of the five original edges gives a $156$-vertex example, which is listed explicitly in the file \texttt{graph156.csv} of the accompanying repository~\cite{repo}. The file is transcribed into the formal proof (Section~\ref{sec:formal}), and two programs check it independently. The script \texttt{block38.py} enumerates each block, and \texttt{solver156.py} gives the degree conditions on all $156$ vertices to the CP-SAT solver of Google OR-Tools~\cite{ORTools}, which finds them infeasible.

\section{Formal verification}\label{sec:formal}
Both theorems, including the existence of $f_6$ and its bounds, and every other numbered result are formalized in Lean~4.37.0~\cite{Lean} with Mathlib v4.37.0~\cite{mathlib}. The Lean project \texttt{SixDivisible} in the accompanying repository~\cite{repo} builds with \texttt{lake build}. The proofs have no \texttt{sorry} and use only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Several statements are proved in more generality than needed here; the principal declarations are listed below.

\begin{center}\small\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.36\linewidth}>{\raggedright\arraybackslash}p{0.60\linewidth}@{}}\toprule
Here & Lean\\\midrule
Lemma~\ref{cap} & \texttt{capacity}\\
Hakimi's theorem after Lemma~\ref{cap} & \texttt{orientable\_iff}\\
Corollary~\ref{capcount}, inequality~\eqref{count} & \texttt{orient\_defi}, \texttt{count\_good}\\
Inequality~\eqref{low} & \texttt{moment\_bound}\\
Lemma~\ref{cs} & \texttt{graph\_CS}\\
Formula for $\Gamma(d)$, Lemma~\ref{one} & \texttt{vertex\_factor}, \texttt{one\_vertex}\\
Inequality~\eqref{opt} and the one before it & \texttt{square\_bound}, \texttt{opt\_bound}\\
Theorem~\ref{main} & \texttt{six\_divisible\_bound'}, \texttt{below\_seven}\\
Component form of Theorem~\ref{main} & \texttt{six\_divisible\_components}\\
Remark~\ref{rem:def} & \texttt{moment\_bound}, \texttt{defi\_le\_psi}, \texttt{psi\_of\_orientable}\\
Proposition~\ref{blocks} & \texttt{has\_block\_all}, \texttt{has\_of\_block}, \texttt{block\_liminf}\\
Edge bound for signal blocks & \texttt{SignalBlock.card\_le}\\
Lemmas~\ref{group} and~\ref{signal} & \texttt{grp}, \texttt{hub}, \texttt{block38}\\
Theorem~\ref{lower} & \texttt{has\_lower}, \texttt{has\_all}, \texttt{afk\_fails}\\
The file \texttt{graph156.csv} & \texttt{graph156\_free}, \texttt{has\_156\_file}\\
Bounds on $f(n,6)$ for each $n$ & \texttt{f6\_finite}\\
Existence of $f_6$ and its bounds & \texttt{fekete}, \texttt{f6\_bounds}\\
Remark~\ref{moduli}: bounds for $f(n,2\ell)$ & \texttt{capacity}, \texttt{uncharged\_bound}, \texttt{linbound\_two\_q}\\
Remark~\ref{moduli}: Liu's constant & \texttt{uncharged\_ge\_liu}, \texttt{liu\_bound}, \texttt{liu\_ten}\\
Remark~\ref{moduli}: the bound for $k=10$ & \texttt{square\_bound\_q}, \texttt{ten\_bound}\\\bottomrule
\end{tabular}\end{center}
The $38$-vertex block enters the formal proof as an explicit list of $110$ pairs with multiplicities. The file \texttt{graph156.csv} is transcribed into the formal proof row by row, and the script \texttt{check\_transcription.py} confirms that the transcription matches the file. In \texttt{has\_block\_all} the coefficient $e-1-(k-1)h$ is a natural number, truncated at $0$; when it would be negative, the formal statement is the stronger bound $f(n,k)\ge g(n,k)$. Not formalized are the numerical optimization in Section~3, which only motivates the choice of constants, and the results quoted from other papers.

\section{Remarks}\label{sec:remarks}
\begin{remark}[Other moduli]\label{moduli}
Let $k=2\ell$ with $\ell$ an odd prime. Replacing $1-d^2$ by $1-d^{\ell-1}$ over $\F_\ell$ in the proof of Lemma~\ref{cap} shows that every edge set can be switched along a cut to one with an orientation of indegree at most $\ell-1$. Taking $D=0$ in the analogue of~\eqref{low} gives $f(n,2\ell)\le c(p)\,n$ for every $0<p<\frac12$, where
\[c(p)=\frac{1-(\ell-1)\log_2\frac p{1-p}}{\log_2(2(1-p))},\]
and a crude choice gives $f(n,2\ell)\le3\ell n$. Let $\lambda_\ell$ be the least $\lambda>2(\ell-1)$ with $\lambda\bigl(1-H_2(\frac{\ell-1}\lambda)\bigr)\ge1$, where $H_2$ is the binary entropy. By Gibbs' inequality every $c(p)$ satisfies this inequality, and $p=\frac{\ell-1}\lambda$ gives $c(p)\le\lambda$ for every such $\lambda$. So optimizing $p$ gives exactly $f(n,2\ell)\le\lambda_\ell n$. Charging for unused capacity as in Section~3, with $\max(0,\ell-1-d_T(v))$ in place of $\max(0,2-d_T(v))$, improves this for $k=10$: $f(n,10)\le12.018\,n$, while $12.046<\lambda_5\le12.047$.
\end{remark}
The constant $\lambda_\ell$ is that of~\cite[Cor.~3.7]{Liu}, which also covers odd prime powers $\ell$. Vertex splitting and Petersen's theorem give $f(n,2\ell)\le f(n,2^j)=(2^j-1)n-2^{j-1}$ whenever $2^j\ge2\ell$~\cite{AFK,Petersen}. For $k=10$ this is $15n-8$, which the bound above improves. For $k=14$ it is also $15n-8$, which is why we state the charged bound only for $k=10$, where it improves on splitting.

\end{document}